\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\title{Sharp Uniform Cover-Time Tails for Conditioned\\Finite-Variance Galton--Watson Trees}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The annealed cover time of simple random walk on a critical
finite-variance Galton--Watson tree conditioned to have \(n\)
vertices has a uniform Weibull upper tail of exponent \(2/3\)
after scaling by \(n^{3/2}\). The exponent is optimal uniformly
in \(n\) for each nondegenerate offspring law. The same assertions
hold for the cover-and-return time. In combination with the known
weak limits, the upper bound yields convergence of moments and
Wasserstein convergence for the Brownian continuum random tree
scaling.
\end{abstract}

Let \(\xi\) be nondegenerate, critical, and have variance
\(0<\sigma^2<\infty\). For admissible \(n\), write \(T_n\) for the
Galton--Watson tree conditioned to have \(n\) vertices,
\(\tau_n\) for the discrete-time root-started cover time, and
\(\tau_n^+\) for the time to cover and then return to the root.
Probabilities below include both the tree and the walk.

\begin{theorem}
There are constants \(c,C>0\), depending on the offspring law,
such that for \(t\ge1\) and admissible \(n\),
\[
 \Pp(\tau_n>t n^{3/2})\le \Pp(\tau_n^+>t n^{3/2})
 \le C e^{-c t^{2/3}}.
\]
For every \(\beta>2/3\) and every \(a>0\),
\(\sup_n\E\exp(a(\tau_n/n^{3/2})^\beta)=\infty\), and likewise
with \(\tau_n^+\).
After multiplication by \(\sigma n^{-3/2}\), both times
converge in every finite Wasserstein distance \(W_p\), \(p\ge1\),
to their respective Brownian CRT limits.
All positive moments converge, as do stretched-exponential
moments of exponent \(2/3\) with sufficiently small coefficient.
\end{theorem}

\section{Fringe counts and metric entropy}

Write \(B_h(T)\) for the number of fringe subtrees of height
at least \(h\), where \(h\) is a positive integer.
If \(T\) is the unconditioned tree and \(S_j\) is the sum of
\(j\) independent offspring variables, the expected number of
fringe subtrees in \(T_n\) with a property \(\mathcal P\) equals
\[
 n\sum_{k=1}^n \Pp(|T|=k,\ \mathcal P(T))
       \frac{\Pp(S_{n-k}=n-k)}{\Pp(S_n=n-1)}
\]
by the fringe-subtree expectation formula in \cite[Lemma~5.1]{Janson}.
The lattice local central limit theorem bounds the ratio by a
constant for \(k\le n/2\), and by
\(C\sqrt n/\sqrt{1+n-k}\) for all \(k\); finite exceptional
admissible sizes can be absorbed into the constants. The
unconditioned survival probability is \(O(1/h)\): the offspring
generating function expansion at one gives
\(q_{h+1}=q_h-\sigma^2 q_h^2/2+o(q_h^2)\) for the survival
probabilities \(q_h\), which tend to zero. Thus the small-\(k\)
part for \(\mathcal P=\{\mathrm{height}\ge h\}\) is \(O(n/h)\).
Dwass's formula and the same local bound give
\(\Pp(|T|=k)=O(k^{-3/2})\). The \(k>n/2\) part is therefore
\(O(\sqrt n)\) even without the height restriction. We have shown
\[
 \E B_h(T_n)\le C(n/h+\sqrt n).
\]

Take the root and the vertices counted by \(B_h(T_n)\) from
a least-populated depth residue class modulo \(h\).
These form a \(2h\)-net: a vertex of depth at least \(2h\)
has an ancestor in that class at distance between \(h\) and
\(2h-1\), and shallower vertices are covered from the root.
For the graph metric \(d\), this proves
\[
 \E N_d(2h)\le 1+C(n/h^2+\sqrt n/h).
\]
Put \(J=\lfloor\log_2\sqrt n\rfloor\), \(r_j=4\sqrt n\,2^{-j}\)
for \(0\le j\le J\). Taking \(h=\lceil\sqrt n\,2^{-j}\rceil\)
gives \(\E N_d(r_j)\le C4^j\).
Markov's inequality and summation over the scales show that
\(N_d(r_j)\le\exp(u^2+C_0(j+1))\) simultaneously, outside an
event of probability \(Ce^{-c u^2}\) for \(u\ge1\).
The diameter \(D\) is at most \(C u\sqrt n\) with the same
exception probability by \cite[Theorem~1.2]{ABDJ}.
Append all vertices as the last net at scale zero.

The pinned Gaussian free field on a tree has increment variance
equal to graph distance. Let \(M\) be the conditional expectation
of its maximum. For each vertex, telescope the field through
representatives at the successive scales. The expected maximum
at the first net is bounded by
\(\sqrt{2D\log(2N_d(r_0))}\).
At level \(j\ge1\) the increments of the telescoping sum have
variance at most \(r_{j-1}+r_j\) and at most the product of
the two net sizes as possible pairs. The centred Gaussian maximum
bound therefore gives, on the good event,
\[
 M\le C n^{1/4}\left(u^{3/2}
       +\sum_{j\ge1}2^{-j/2}(u+\sqrt{j+1})\right)
   \le C n^{1/4}u^{3/2}.
\]

\section{Covering, returning, and sharpness}

By Zhai's cover-time bound \cite[Theorem~1.1]{Zhai}, conditionally
on the tree the unit-rate continuous-time cover time is at most
\(C(n-1)(M^2+\sqrt{\lambda D}\,M+\lambda D)\) except with
probability \(Ce^{-c\lambda}\), for \(\lambda\) above a universal constant.
Choose \(\lambda=C_1u^2\) for \(C_1\) large enough. The good-event bound on this expression
is \(C n^{3/2}u^3\), giving the asserted upper tail for the
continuous-time walk. Independent Poissonization transfers it to
the jump chain: a continuous cover by time \(s\) covers in
at most \(2s\) jumps unless the unit-rate clock has made more
than \(2s\) jumps by then. The extra probability is \(e^{-cs}\).
Rounding the thresholds is harmless.

The maximum expected time to hit the root is at most
\(2(n-1)D\) by the commute-time formula.
The strong Markov property at the cover time and Markov's
inequality on successive blocks of length
\(\lceil 4(n-1)D\rceil\) give geometric decay of the remaining
return tail. On the same diameter event the time
\(C n^{3/2}u^3\) accommodates a number of such blocks of order
at least \(u^2\). This proves the bound for \(\tau_n^+\).
The trivial tree needs no bound.

For sharpness, choose an integer \(k\ge2\) with \(\Pp(\xi=k)>0\);
also \(\Pp(\xi=0)>0\) by criticality and nondegeneracy.
Prescribe the plane tree with \(m\) consecutive internal spine
vertices, each of offspring count \(k\), with one prescribed
continuation and \(k-1\) side leaves. Its spine ends in a leaf
at distance \(m\) from the root, and \(n=km+1\).
The prescribed tree has conditional probability at least
\(e^{-C n}\): its unconditioned probability is
\(\Pp(\xi=k)^m\Pp(\xi=0)^{(k-1)m+1}\), and the conditioning
denominator is at most one.
Ignore side excursions. On the spine the walk is simple symmetric,
reflected at \(0\) and killed at \(m\). For the killed transition
operator \(K\),
\[
 K f=\cos(\pi/(2m))f,\qquad f(i)=\cos(\pi i/(2m)).
\]
Since \(0\le f\le1\) and \(f(0)=1\), the survival probability
for \(\lfloor n^3\rfloor+1\) spine steps is at least \(e^{-C'n}\).
The actual walk makes at most one spine step per tick, so the
annealed probability of \(\tau_n>n^3\) is at least \(e^{-C''n}\)
along these sizes. For \(\beta>2/3\) its contribution to the
moment is at least \(\exp(a n^{3\beta/2}-C''n)\), which diverges.
This is finite-size sharpness, not an assertion about the sharp
tail of the limiting CRT variable.

The weak convergence with the stated normalization is
\cite[Example~1 and Corollaries~1.3, 1.5]{ACMM}.
The uniform bound implies uniform integrability of every
polynomial moment, and of a small stretched-exponential moment
by applying the bound with a slightly larger coefficient.
Weak convergence plus moment convergence gives the stated
Wasserstein convergence. The finite-variance moment-convergence
conclusion also appears in Croydon's conference abstract
\cite{Croydon}; we distinguish that conclusion from the
two-sided sharp uniform exponent established here.

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\bibitem{ABDJ} L. Addario-Berry, L. Devroye and S. Janson,
\emph{Sub-Gaussian tail bounds for the width and height of
conditioned Galton--Watson trees}, arXiv:1011.4121v1.
\bibitem{ACMM} G. Andriopoulos, D. A. Croydon, V. Margarint and
L. M\'enard, \emph{On the cover time of Brownian motion on the
Brownian continuum random tree}, arXiv:2410.03922v2.
\bibitem{Croydon} D. Croydon, \emph{Cover times of random walks
on some special trees}, ICMS conference abstract, 2025.
\bibitem{Janson} S. Janson, \emph{Asymptotic normality of fringe
subtrees and additive functionals in conditioned Galton--Watson
trees}, arXiv:1312.1211v1.
\bibitem{Zhai} A. Zhai, \emph{Exponential concentration of cover times},
arXiv:1407.7617v1.
\end{thebibliography}
\end{document}